\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.94in,top=1.02in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,booktabs,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Rational subsums with fixed sparse Mersenne shifts},
 pdfsubject={A single sequence for all positive rationals after sufficiently many halvings}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathcal T}
\newcommand{\cK}{\mathcal K}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=5pt}
\begin{document}
\begin{center}
{\fontsize{16.5}{20}\selectfont\bfseries Rational subsums with fixed sparse Mersenne shifts\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Erd\H{o}s problem~257 asks whether every infinite subsum of the Lambert
series \(\sum_{d\ge1}1/(2^d-1)\) is irrational. We show that for almost every
positive real \(x\), all sufficiently late halvings \(x/2^m\) are infinite
subsums of this series. We prove that changing \(2^d-1\) to \(2^d-2\) at a single
sparse set of exponents makes this true for \emph{every positive rational}
\(x\). Each representation is unique. The number of halvings needed is unbounded even
for \(1<x<2\). Given any \(g(X)\to\infty\), we can achieve this with
\(O(g(X)\log X)\) changes through exponent \(X\). For a prescribed
finite list of rationals, \(O(\log X)\) changes suffice. We also prove
that restoring the original denominators in such a representation gives
a rational sum exactly when it uses only finitely many changed terms.
For the original
series, fix a positive rational \(x\). We prove that for some \(\delta>0\)
and all sufficiently large \(m\), the greedy approximation to \(x/2^m\)
falls short by at most the sum of the remaining terms at every step
\(n\le m^{1+\delta}\).
\end{abstract}

\section{One choice of denominators}\label{sec:intro}

Write down the numbers
\[
            1,\quad \frac13,\quad \frac17,\quad \frac1{15},
            \quad \frac1{31},\quad\ldots,\quad \frac1{2^d-1},\quad\ldots
\]
and decrease the denominators at a sparse set of indices by one. Now hand the list to
someone else, who names a positive rational number. Can we arrange
that, after sufficiently many halvings, their number is a sum of
infinitely many distinct terms on our list?

We can, and every further halving works too. Yet the other person can
delay success for as many halvings as they please, even if we require
them to choose a rational between 1 and 2. Both assertions concern
the very same list.

Put \(w_d=1/(2^d-1)\). Denote the set of changed indices by \(E\subseteq\{3,4,\ldots\}\) and write
\[
 v_d=\frac1{2^d-1-\ind_E(d)},\qquad
 K_E=\biggl\{\sum_{d\in D}v_d:D\subseteq\N\biggr\},
 \qquad \N=\{1,2,\ldots\}.
\]
We include finite sums and zero in \(K_E\). We count a change at every
\(d\in E\), whether or not the term is used. The set \(E\) fixes the
list. The set \(D\) selects terms from it and may vary with \(x\) and \(m\).

\begin{theorem}\label{thm:fixed}
For any function \(g(X)\to\infty\), however slowly, there is a set \(E\) with
\(\#(E\cap[1,X])=O(g(X)\log X)\) such that for each \(x\in\Q_{>0}\)
there is an \(m_0(x)\) for which
\begin{equation}\label{eq:goal}
               \frac{x}{2^m}=\sum_{d\in D}v_d
          \qquad\text{for every integer }m\ge m_0(x),
\end{equation}
with a unique set \(D=D(x,m)\), necessarily infinite.
We may leave any prescribed initial segment unchanged.
For \(x\) restricted to a prescribed finite list, we can take
\(\#(E\cap[1,X])=O(\log X)\).
\end{theorem}

How much must \(D\) change when we halve the target again?
For any two distinct sufficiently late halvings of the same \(x\),
the indices at which the selections differ have \emph{divergent}
reciprocal sum (Corollary~\ref{cor:halves}), even though
\(\sum_{d\in E}1/d<\infty\) for the list we construct.

\subsection{Where the binary analogy breaks down}

In a binary expansion we can replace \(2^{-d}\) by the sum of all the
later terms. This is why the two choices at a given digit leave no gap.
For instance, \(0.0111\ldots\) and \(0.1000\ldots\) both give \(1/2\).
With our reciprocals the two choices leave a gap at \emph{every} step,
whatever the set \(E\).

Indeed, put \(R_d=\sum_{k>d}v_k\). Even the largest possible term at
\(d+1\) is at most \(w_d/2\). Since \(w_{d+j}<2^{-j}w_d\) for \(j\ge1\),
\begin{equation}\label{eq:gap}
              R_d\le\frac12\sum_{k\ge d} w_k < w_d\le v_d .
\end{equation}
After the choices up to \(d-1\), a remainder in \((R_d,v_d)\) is too
large to make up by skipping \(v_d\) and too small to take it.
The first difference between two selections therefore outweighs
everything that follows. This proves uniqueness. For ordinary Mersenne
terms see Kova\v{c} and Tao \cite[Remark~4.1]{KT}.

The gaps also explain why the wait in Theorem~\ref{thm:fixed} can
be arbitrarily long. The set \(K_E\) is closed and nowhere dense
\cite[p.~251]{Kakeya}. Indeed, summation maps the compact space
\(\{0,1\}^{\N}\) continuously and injectively onto \(K_E\), hence
homeomorphically. For any \(N\), the finite union
\(\bigcup_{m=1}^{N}2^m K_E\) is still closed and nowhere dense.
Every open interval in \((0,\infty)\) therefore contains a rational
\(x\) with \(x/2^m\notin K_E\) for all \(1\le m\le N\). We can make
the first million halvings miss, even if we insist that \(0<x<1\).

\subsection{Almost every real and every rational}

How much do the gaps cost us? Fix \emph{any} \(E\), even
\(E=\varnothing\). For almost every positive real \(x\), all sufficiently
late halvings \(x/2^m\) are infinite subsums of this one list.

To see this, let \(K_E^{(m)}\) consist of the subsums using only
indices \(d>m\). Its Lebesgue measure is exactly \(2^{-m}\), the
length of the interval filled by the corresponding binary tail.
For ordinary Mersenne terms see Cook \cite[Theorems~1.8 and~1.9]{Cook}.
We give the short argument for both shifts, following Nitecki
\cite[Theorem~4(1)]{Nitecki}, who attributes the formula to
Hornich \cite{Hornich}.

Each choice at \(m+1,\ldots,n\) gives a partial sum \(s\) and an
interval \([s,s+R_n]\) containing all its completions. By \eqref{eq:gap}
these \(2^{n-m}\) intervals are disjoint. Their unions decrease to
\(K_E^{(m)}\), since a point that survives every stage determines
consistent choices and \(R_n\to0\). For \(d\ge3\) we have
\[
 0<v_d-2^{-d}\le \frac{2\cdot4^{-d}}{1-2^{1-d}}<3\cdot4^{-d},
\]
and the outer bounds hold also at \(d=1,2\). Summing gives
\(0<R_n-2^{-n}<4^{-n}\). Thus
\[
                    |K_E^{(m)}|=\lim_{n\to\infty}2^{n-m}R_n=2^{-m}.
\]
Rescale by \(2^m\). The set \(2^mK_E^{(m)}\) has measure one inside
\([0,2^mR_m]\), which extends less than \(2^{-m}\) beyond \([0,1]\).
If \(x/2^m\notin K_E\), then \(x\) misses this rescaled set.
Adding the bounds for the missing portions of \([0,1]\) gives
\[
 \bigl|\{x\in[0,1]: x/2^m\notin K_E \text{ for some } m\ge M\}\bigr|
        \le \sum_{m\ge M}2^{-m}=2^{1-M}.
\]
For \(M=21\) this is less than one millionth. Letting \(M\to\infty\)
proves the assertion on \([0,1]\), since finite sums account for only
countably many targets over all \(m\). Multiplying \(x\) by a power
of two only shifts the halving index, so the assertion extends to
all positive reals up to a set of measure zero.

A set of measure zero can contain every rational. Erd\H{o}s
\cite[p.~105]{E} asked whether every infinite subsum of the \(w_d\)
is irrational (problem~257 in Bloom's list \cite{Bloom}). If so, for
\(E=\varnothing\) \emph{every} positive rational is exceptional.
Theorem~\ref{thm:fixed} gives one sparse \(E\) for which \emph{none} is.

\newpage
\subsection{What happens without changes?}

Erd\H{o}s \cite[p.~105]{E} also asked about bounded changes to
\(2^d\). Kova\v{c} and Tao \cite[Section~5, p.~17]{KT} obtained
\(3/4\) by summing over \emph{all} exponents with denominators
\(2^d+b_d\), \(1\le b_d\le5\). In our earlier work
\cite[Theorems~1 and~2]{Earlier} we used \(2^d-b_d\) with
\(b_d\in\{1,4\}\) to represent every sufficiently small positive
real with \(O(\log X/\log\log X)\) changes through \(X\). Even with
real shifts in \([1,3]\), a uniform sublinear count was impossible
for those targets. There the changes could depend on the target.
Here we fix them in advance and use only shifts 1 and 2.

In binary, once we have represented a number, we can halve it by
moving each chosen digit one place to the right. For the original
Mersenne terms this always gives too little. Moving from \(1/3\)
to \(1/7\) falls short of \(1/6\), and in general
\[
                 w_{d+1}=\frac1{2^{d+1}-1}
                   <\frac1{2^{d+1}-2}=\frac{w_d}{2}.
\]
For \(d\ge2\) a change at \(d+1\) repairs this one step. We can
choose a fresh selection at each halving, but all the permitted
repairs must be fixed before we know the target.

For the original sequence we can bound how long the search for a
representation must run before it can fail. Starting with a target \(q\), take each
term in order if it fits in the remainder. The search \emph{survives
through \(N\)} if after every step \(d\le N\) the remainder is at most
the sum of all the terms still to come.

\begin{theorem}\label{thm:ordinary}
For each positive rational \(x\) there is a \(\delta=\delta(x)>0\)
such that, for all sufficiently large integers \(m\), the greedy
search for \(x/2^m\) using \(w_d\) survives through
\(\lfloor m^{1+\delta}\rfloor\).
\end{theorem}

For \(0<x\le1\) the first \(m\) terms are all too large.
Theorem~\ref{thm:ordinary} goes beyond any fixed multiple of
this wait. The target varies with \(m\), so this gives no single
rational that survives forever. The original question remains open.

\subsection{How the two results fit together}

Since \(w_d=2^{-d}+2^{-2d}+2^{-3d}+\cdots\), choosing \(w_d\)
writes a 1 at \(d,2d,3d,\ldots\) before carrying. A first failure at \(n\) forces the choices through
\(n\) to supply almost another \(n\) places of the target from
repetitions alone.

Here is where rationality helps. In binary, \(1/(3\cdot 2^m)\)
and \(65/(127\cdot 2^m)\) start with \(m\) zeros followed by
repetitions of \(01\) and \(1000001\), respectively. These are
digits of the targets. In the first case, once past those \(m\)
zeros, moving the binary point two places to the right leaves the
fractional part unchanged. The repetitions of our chosen terms must therefore
produce almost the same fractional part at many different positions.
For a general rational the same comparison works at spacings divisible
by its eventual binary period. Section~\ref{sec:overlap} shows how these
demands constrain the \emph{same} earlier choices.

A repetition at \(l\) can come from any divisor of \(l\).
We adapt a sieve idea of Tao and Ter\"av\"ainen \cite[Section~1.2]{TT}
to make the troublesome divisors small enough that in
Theorem~\ref{thm:ordinary} none could have been selected. In
Theorem~\ref{thm:fixed} we move their repetitions using
\[
           \frac1{2^d-2}=\frac12 w_{d-1}
                       =\sum_{a\ge1}2^{-[a(d-1)+1]} .
\]
The first digit stays at \(d\). Section~\ref{sec:placement} places
the changes so that the other digits, now one place after multiples
of \(d-1\), do not spoil the comparisons at any scale.

\newpage
\section{What a first failure would force}\label{sec:first}

We use the greedy rule for the \(v_d\), allowing \(E=\varnothing\).
By \eqref{eq:gap}, whenever a representation exists, the rule must
find it. Conversely, if the search never fails, the remainder tends
to zero with the tail, giving a representation. For the ordinary
weights see Cook \cite[Theorem~1.11]{Cook}.

We may assume \(0<x\le1\). Replacing \(x\) by \(2^{-b}x\le1\)
for fixed \(b\ge0\) replaces \(m\) by \(m-b\). We can halve the
exponent \(\delta\) in Theorem~\ref{thm:ordinary} since eventually
\((m-b)^{1+\delta}>m^{1+\delta/2}\).
For fixed \(x\) and large \(m\) the reduced denominator of
\(q=2^{-m}x\) is divisible by four. Every finite sum of the \(v_d\)
has denominator odd or twice odd and so cannot equal \(q\).

\subsection{Why appending the skipped term gives a close approximation}

Suppose the first failure is at \(n\). We have \(n>m\), since through
step \(m\) the terms exceed \(q\) and the unused tail exceeds \(2^{-m}\).
Taking a term reduces the remainder and the available tail by the
same amount. Hence failure follows a skip. Append that skipped term
to the terms already taken, write \(f(d)\) for the indicator of the
resulting selection and let \(S=\sum_d f(d)v_d\). Thus \(f(n)=1\)
and \(f\) vanishes outside \(m<d\le n\). The remainder just before
step \(n\) lies strictly between the following tail and \(v_n\), so
\begin{equation}\label{eq:error}
 0<S-q<v_n-\sum_{d>n}v_d<v_n-2^{-n}
       \le \frac{2\cdot4^{-n}}{1-2^{1-n}}<3\cdot4^{-n}
\end{equation}
for large \(n\). Thus \(S\) agrees with \(q\) to within three units
at binary place \(2n\), although we made choices only through \(n\).

For \(l\ge2\) the number of contributions at place \(l\) before carrying is
\begin{equation}\label{eq:F}
 F(l)=\sum_{\substack{d\mid l\\d\notin E}} f(d)
      +\sum_{\substack{d\in E\\d-1\mid l-1}} f(d).
\end{equation}
If we move the binary point to just after position \(y\), the terms
to its left contribute an integer. The sum to its right, including
any carries it will generate, is
\begin{equation}\label{eq:T}
 T(y)=\sum_{j\ge1}2^{-j}F(y+j)
       \equiv 2^{y-m}x+e_y\pmod1,\qquad
 e_y=2^y(S-q)<3\cdot 2^{y-2n}.
\end{equation}
We call \(T(y)\) the reading at the positive integer \(y\).
A reading can exceed one. Its integer part counts carries to the
left, as in Hong's analysis of truncated weights \cite[Section~3]{Hong}.

For \(n\le y\le2n-2\), every contribution of \(v_n\) after its first
is still to the right of the point. Together they give
\begin{equation}\label{eq:strict}
                  T(y)\ge 2^y(v_n-2^{-n})>e_y .
\end{equation}
Thus if \(2^{y-m}x\) is an integer, the reading must be at least one.
Later we will subtract some contributions common to several readings.
The same strict bound holds as long as we leave the copies of \(v_n\)
untouched.

\smallskip
\noindent\emph{The same fractional part at several positions.}
Let \(P\) be an eventual binary period of \(x\), using a zero
tail for dyadic rationals.
For \(P\mid y\) and \(y-m\) past the initial nonperiodic part,
the fractional part \(\{2^{y-m}x\}\) has a common value \(c_m\).
There are at most \(P\) such values as \(m\) varies, zero for
dyadic \(x\) and non-dyadic rationals otherwise. We will compare
\eqref{eq:T} at several such positions well below \(2n\).

\section{Reading the same choices at different spacings}\label{sec:overlap}

Consider an integer \(Y\) divisible by 3 with \(Y\) near \(1.4n\).
For the moment use ordinary weights. Selecting \(Y/3+1\) writes one
digit at each of the following places, among others.
\[
\begin{array}{c|cccc}
 \text{position of the point}&Y/3&2Y/3&Y&4Y/3\\
 \text{place of the digit}&Y/3+1&2Y/3+2&Y+3&4Y/3+4\\
 \text{value after moving the point}&1/2&1/4&1/8&1/16
\end{array}
\]
At \(Y\) and \(4Y/3\) we are past \(n\), so only repetitions can
contribute. Doubling \(Y/3\) twice gives an extra test at \(4Y/3\)
that division of \(Y\) alone would miss.

Which copies in \(T(y)\) can we trace back this way? For integral
\(y\), a copy at \(y+j=ad\) comes from \(d\). If \(a\mid y\), then \(a\mid j\)
and the same choice occurs \(j/a\) places after \(y/a\). We keep
exactly these copies in a sum \(B_y\). Doubling \(y\) and \(a\)
doubles the offset \(j\), squaring the contribution \(2^{-j}\).
We first find which fractional parts these \(B_y\) can have in
common. We then choose positions where the omitted copies have
little effect.

\subsection{The comparison for binary words}

We give the choices more freedom by allowing independent binary
words \(X_y=(b_{y,j})_{j\ge1}\) at rational positions \(0<y<2n\).
We require only that \(X_y=0\) for \(y\ge n\). For \(X=(b_j)_{j\ge1}\) put
\[
 D_a(X)=\sum_{j\ge1}b_j2^{-aj},\qquad
 B_y=\sum_{a\ge1}D_a(X_{y/a}),\qquad
 \beta=\sum_{a\ge2}w_a .
\]
Thus \(D_a\) reads the digits with a spacing of \(a\) places. Since
\(D_a\le w_a\),
\begin{equation}\label{eq:cap}
   0\le B_y\le
   \begin{cases}
    1+\beta & (0<y<n),\\
    \beta & (n\le y<2n).
   \end{cases}
\end{equation}
Summing through \(a=12\) and bounding the rest by
\(2^{-12}/(1-2^{-13})\) gives \(0.606<\beta<0.607\).
By Erd\H{o}s's theorem on Lambert series \cite[p.~63]{Lambert},
\(1+\beta=\sum_{d\ge1}w_d\) is irrational.

For comparison, Hong \cite[Lemma~4.1]{Hong} uses the partial sum
\(\sum_{a=2}^r w_a<1\) to force a zero carry at certain positions
when only the first \(r\) copies of each weight are kept. Here we
also need to exclude nonzero rational fractional parts.

The zero words give a common fractional part of zero. At the other
extreme, filling every word below \(n\) with ones gives the upper
bounds in \eqref{eq:cap}, with common fractional part \(\beta\).
We will exclude even approximate agreement at any fixed distance
from these two possibilities. Write \(\norm{z}\) for distance to
the nearest integer.

\begin{lemma}\label{lem:test}
Let \(0<c<1\), \(c\ne\beta\), and set
\[
 \sigma=\min(\norm c,\norm{c-\beta}),\qquad
 \eps=\min(1/128,\sigma/4),\qquad
 J=\lceil\log_2(16/\sigma)\rceil .
\]
Start with \(n<Y<2n\) rational. For every \(2\le a\le J\) include
\(Y/a\) and double it repeatedly, including each position up to and
including the first one at least \(n\). Among these positions and \(Y\)
there is a \(y\) with
\[
                            \norm{B_y-c}>\eps .
\]
\end{lemma}

\newpage
\begin{proof}
If \(c>\beta\), the bound at \(Y\) suffices. Otherwise we can
reduce to a target \(b=\min(c,\beta-c)=\sigma\le\beta/2\).
Indeed, complementing all the bits at positions below \(n\) replaces
\(B_y\) by \(1+\beta-B_y\) below \(n\) and by \(\beta-B_y\) above
or at \(n\). This works because \(y/a<n\) for every \(a\ge2\).
Apply the complementation if \(c>\beta/2\).

Suppose all the distances are at most \(\eps\). By \eqref{eq:cap}
each tested reading is within \(\eps\) of \(b\) or of \(1+b\).
Call these readings low and high, respectively. Every tested
position at least \(n\) has a low reading.

\smallskip
\noindent\emph{A low reading forces a low reading at half the position.}
Suppose \(B_y\) is low and \(B_{y/2}\) high. A contribution
\(2^{-aj}\) at \(y/2\) reappears at \(y\) as its square
\(2^{-2aj}\), from exactly the same bit at multiplier \(2a\).
Distinct pairs \((a,j)\) stay distinct. In particular, at \(y/2\)
there is space for one half and two quarters, corresponding to
\((1,1),(1,2),(2,1)\).

The unused part of the bound \(1+\beta\) at \(y/2\) is at most
\(\beta-b+\eps\). If \(b\le\beta-1/2+\eps\), the half must be
present or both quarters must be present, since omitting a half
and a quarter costs \(3/4\). Squaring gives
\[
                  B_y\ge 1/8>\beta-1/2+2\eps\ge b+\eps .
\]
If \(b>\beta-1/2+\eps\), less than a half is unused. The half
and at least one quarter must be present. Now
\[
                  B_y\ge 1/4+1/16>\beta/2+\eps\ge b+\eps .
\]
Both conclusions contradict the low reading. Following each chain
backwards, we deduce that every tested reading is low.

\smallskip
\noindent\emph{The repetitions can no longer supply the target.}
Put \(u=b+\eps<0.312\). For \(2\le a\le J\) we have
\(D_1(X_{Y/a})\le B_{Y/a}\le u\).
Since the sum of the \(a\)-th powers of nonnegative summands is at
most the \(a\)-th power of their sum, \(D_a(X_{Y/a})\le u^a\).
There is no \(D_1\) contribution at \(Y\). Hence
\[
 b-\eps\le B_Y\le\frac{u^2}{1-u}+\sum_{a>J}w_a
        <0.46u+b/8\le0.70b .
\]
Here \(w_a<2^{1-a}\), \(2^{-J}\le b/16\) and \(u\le5b/4\).
But \(b-\eps\ge3b/4\).
\end{proof}

\subsection{Which divisors give these readings?}\label{sec:divisors}

Return to the selection \(f\) from Section~\ref{sec:first}. Take
\(b_{y,j}=f(y+j)\) at integral \(y\) and take the zero word at
nonintegral \(y\). These words vanish for \(y\ge n\).
Collecting the terms of \(B_y\) by place gives
\begin{equation}\label{eq:G}
 B_y=\sum_{j\ge1}2^{-j}G_y(j),\qquad
 G_y(j)=\sum_{\substack{a\mid j\\a\mid y}} f((y+j)/a)
            \quad(y\text{ integral}).
\end{equation}
Indeed the bit with multiplier \(a\) at place \(j\) has index
\(y/a+j/a\). Write \(\tau(j)\) for the number of positive divisors
of \(j\). Since \(G_y(j)\le\tau(j)\le j\), the part of \(B_y\)
after \(L\) places is at most \((L+2)2^{-L}\).
For ordinary weights, the difference between \(T(y)\) and \(B_y\)
comes entirely from multipliers \(a\) dividing \(y+j\) but not \(j\).

For example, if \(6\mid y\), the third place counts just the
choices at \(y+3\) and \(y/3+1\). Suppose \(y+3=3pp'\) for distinct
large primes \(p,p'\). The ordinary reading \(T(y)\) can also count
\(1,3,p,3p,p',3p'\). The first two are too small to be selected once
\(m\ge3\). The four others are the difficulty. They use part of
the large factor \(pp'\), whereas \eqref{eq:G} uses it all.

We will handle all the partial products at once without prescribing
the number of large prime factors.
First we dispose of the range where the multipliers are bounded
and no factorization is needed.

\newpage
\section{The first failure must be far beyond the initial wait}
\label{sec:bounded}

If \(n\) is only a bounded multiple of \(m\), some divided positions
\(Y/t\) may still lie among the first \(m\) zeros. We cannot use
periodicity there. Instead, their limiting words are zero, giving
a starting point for an induction.

\begin{lemma}\label{lem:bounded}
Suppose \(\#(E\cap[1,X])=o(X)\). For fixed rational \(0<x\le1\),
along any sequence of first failures with \(m\to\infty\) we have
\(m/n\to0\).
\end{lemma}

\begin{proof}
Suppose on a subsequence that \(m/n\to\rho>0\) and \(c_m=c\)
is fixed. Put \(A=\lceil6/\rho\rceil\). Choose \(1<\lambda<2\)
so that \(\lambda/t\ne\rho\) for \(1\le t\le A\).
We will read at \(Y/t\) for these \(t\), taking \(Y/n\to\lambda\)
and \(P(A!)^2\mid Y\). In particular every \(y=Y/t\) is divisible
by \(P\) and by all integers through \(A\).

Fix a number of places \(L\). For \(j\le L\), any selected term
contributing at \(y+j\) has multiplier \(a\le A\) in either expansion,
since \(d>m\) and \(y+j\le2n+L\). Exclude choices of \(Y\) for which
\[
           Y/t+j=ad\quad\text{or}\quad Y/t+j=a(d-1)+1
\]
for any \(d\in E\), \(a,t\le A\), \(1\le j\le L\).
This excludes \(o(n)\) integers for fixed \(L\), since \(d\le 3n\)
and each tuple fixes \(Y\). In any fixed neighbourhood of \(\lambda\)
there are \(\gg n\) possible ratios \(Y/n\) satisfying the divisibility
condition. We can thus take \(Y/n\to\lambda\) and \(L\to\infty\)
together, using successively smaller neighbourhoods and increasing
\(L\) only once \(n\) is large enough.

For these places all contributions are ordinary and their multipliers
divide \(y\), hence also \(j\). Thus \(F(y+j)=G_y(j)\).
For every \(j\) we have \(F(y+j)\le2(2n+j)/m\) by counting possible
multipliers. The two weighted tails after \(L\) tend uniformly to
zero, so \(T(Y/t)-B_{Y/t}\to0\) for \(t\le A\).

Pass to a further subsequence on which the bits of \(X_{Y/t}\)
converge one at a time for every positive integer \(t\). Denote their
limits by \(Z_t\). If \(\lambda/t<\rho\), every fixed bit eventually
precedes the first possible selection, so \(Z_t=0\). This includes
all \(t>A\). Also \(Z_1=0\), since \(Y>n\).
Absolute summability of the bounds \(2^{-aj}\) gives
\[
                B_{Y/t}\longrightarrow
                M_t=\sum_{a\ge1}D_a(Z_{ta}).
\]
For \(\lambda/t>\rho\) equation~\eqref{eq:T} gives
\(M_t\equiv c\pmod1\), since \(Y/t-m\to\infty\) and \(e_{Y/t}\to0\).
If \(c=0\), \eqref{eq:strict} forces \(M_1\ge1\), contradicting
\(M_1\le\beta\).

For \(c\ne0\) we start with the zero words and work downwards in
\(t\). Write \(C=(\xi_j)_{j\ge1}\) for the binary digits of \(c\).
This rational is non-dyadic, so any word of value at most \(c\) is
lexicographically at most \(C\). Spacing out the digits preserves
this order. Moreover,
\begin{equation}\label{eq:repeat}
            \sum_{a\ge2}D_a(C)
             =\sum_{j\ge1}\frac{\xi_j2^{-j}}{2^j-1}<c ,
\end{equation}
since some digit after the first is one. Suppose \(D_1(Z_s)\le c\)
for every \(s>t\). If \(\lambda/t>\rho\), \eqref{eq:repeat} bounds
the repeated part of \(M_t\) strictly below \(c\). Its primary part
is at most one, so congruence forces \(M_t=c\) and \(D_1(Z_t)\le c\).
For \(\lambda/t<\rho\) the word is zero anyway. At \(t=1\) this
is impossible, since the repeated part alone would have to equal \(c\).
\end{proof}

\section{One set of test positions for a whole range of failures}
\label{sec:block}

To choose the denominators before we know the target, we need test
positions before we know \(n\). We group potential failures by
\(X\le n<2X\), with \(X\) a power of two. A single integer \(U\)
will supply all the positions for this range. A parameter \(k\)
controls how many positions and how many places we inspect. For a
fixed list of targets one sufficiently large \(k\) will suffice.

\subsection{Choosing the positions}

For an integer \(k\ge10\) put \(Q=k!\), \(H=k^2\), and let
\[
 \T=\{Q/r: 0<r\le4,\ r\in\Q,
         \ \text{the reduced numerator and denominator of }r
         \text{ are at most } k\}.
\]
These are at most \(H\) positive integers. Take
\begin{equation}\label{eq:U}
 QX\le U\le(1+1/k)QX,\qquad t\,k!\mid U\quad(t\in\T).
\end{equation}
For \(k\ge P\) each position \(y=U/t=rU/Q\) is a multiple of \(P\).

We record why these positions suffice for Lemma~\ref{lem:test}.
Fix \(J\). If \(Y/n=\sqrt2\), none of the finitely many ratios
\(2^iY/(an)\) used in the lemma equals 1 or 2. Hence throughout
a small open interval \(I\) about \(\sqrt2\), the same doublings
work and all tested positions lie in
\begin{equation}\label{eq:range}
                     [\eta n,(2-\eta)n]
\end{equation}
for some \(\eta>0\). We may take \(I\subset(1,2)\).
Now \(\alpha=U/(Qn)\) belongs to \([1/2,1.1]\). For each such
\(\alpha\) there is a positive rational \(r<4\) with \(r\alpha\in I\).
By compactness a finite list of \(r\)'s suffices, since each works
on an open interval of \(\alpha\)'s. For \(Y=rU/Q\) the ensuing
divisions and doublings use rational multipliers of \(U/Q\) no
larger than 4, again from a finite list. Once \(k\) is large enough
all these positions occur among the \(U/t\). This choice of \(k\)
works for the entire range \(X\le n<2X\).

\subsection{How accurately must we match the readings?}

Suppose we changed and selected the term at 17. Its copies occur
at \(16a+1\), so every positive test position divisible by 16 gets
a contribution of \(1/2\) at the first place. In general the same
happens when \(d-1\) divides every test position for a selected
change at \(d\). To remove \(M\) such contributions put
\[
          A_y(j)=F(y+j)-M\ind_{\{1\}}(j),
          \qquad \widetilde T(y)=T(y)-M/2 .
\]
Only the parity of \(M\) affects the common fractional part. When
that part is zero, a congruence alone cannot distinguish a carry of
one from a carry of zero. Condition~\eqref{eq:abovestrict} below uses
the appended term to rule out zero.

\begin{lemma}\label{lem:match}
Fix a finite nonempty list of rationals \(0<x\le1\). There are
\(L,k_0\) and \(0<\eta<1\) with the following property.
Along a sequence of first failures for these targets with
\(m\to\infty\) and \(m/n\to0\), take any \(k\ge k_0\) and \(U\)
as in \eqref{eq:U} for each failure. For all sufficiently late failures
it is impossible to have a common integer \(M\ge0\) such that
at every \(y=U/t\) in \eqref{eq:range}
\begin{align}
       A_y(j)&=G_y(j) && (1\le j\le L),\label{eq:match}\\
       0\le A_y(j)&\le 3j && (L<j\le H),\label{eq:between}\\
       \sum_{j>H}2^{-j}F(y+j)&\le 1/k ,\label{eq:late}\\
       \widetilde T(y)&>e_y && (y\ge n).\label{eq:abovestrict}
\end{align}
\end{lemma}

\begin{proof}
Take a common period \(P\). The possible \(c=\{c_m-M/2\}\)
form a finite set of rationals, using both parities. Each nonzero
value differs from \(\beta\). Take the largest \(J\) and smallest
\(\eps\) in Lemma~\ref{lem:test} over those values. The longer test
contains each shorter one. Choose \(\eta\) as above and \(k_0\ge P\)
large enough to include all test positions.

By \eqref{eq:match}--\eqref{eq:late} and \(G_y(j)\le j\),
\[
              |\widetilde T(y)-B_y|
                   \le 4(L+2)2^{-L}+1/k .
\]
First take \(L\) large and then increase \(k_0\) so that \(H\ge L\)
and the right side is below \(\eps/2\). All the positions in
\eqref{eq:range} satisfy \(y-m\to\infty\) uniformly and
\(e_y\le3\cdot2^{-\eta n}\). Thus \eqref{eq:T} gives
\(\norm{B_y-c}\le\eps\) eventually. This contradicts
Lemma~\ref{lem:test} if \(c\ne0\). For \(c=0\) use \(y=Y\).
By \eqref{eq:abovestrict}, \(\widetilde T(Y)-e_Y\) is a positive
integer, impossible since \(B_Y\le\beta\).
\end{proof}

\subsection{The integers we need from the sieve}

Since \(t(y+j)=U+tj\) and \(t(y+j-1)=U+t(j-1)\), use the offsets
\[
 \cK=\{tj:t\in\T,\ 1\le j\le H\},\qquad
 \cK'=\{t(j-1):t\in\T,\ 1\le j\le H\}\subseteq\cK\cup\{0\}.
\]
Set \(\gamma=1/(2^{22}H^4)\). We use this small exponent in the
sieve to control the errors from inclusion--exclusion.

\begin{lemma}\label{lem:sieve}
For each sufficiently large fixed \(k\), choose an integer
\(B>\max((4H)^4,\max\cK)\).
Take a fixed positive integer \(W\) supported on primes through \(B\)
such that for all \(t\in\T\), \(\kappa\in\cK\), and primes \(p\le B\),
\[
         t\,k!\mid W,\qquad p\mid W/t,\qquad
         \operatorname{ord}_p(W)>\operatorname{ord}_p(\kappa),
\]
where \(\operatorname{ord}_p\) denotes the exponent of \(p\). As \(X\to\infty\)
there are \(X^{1-o(1)}\) multiples \(U\) of \(W\) in \eqref{eq:U}
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{itm:factors} For every \(\kappa\in\cK\),
\(U+\kappa=\kappa u_\kappa\) with all prime factors of \(u_\kappa\)
greater than \(X^\gamma\). Also no prime \(B<p\le X^\gamma\)
divides \(U\).
\item\label{itm:tails} The following sum over all positions is small.
\begin{equation}\label{eq:tails}
 \sum_{t\in\T}\sum_{j>H}2^{-j}
       \bigl(\tau(U/t+j)+\tau(U/t+j-1)\bigr)<1/k .
\end{equation}
\end{enumerate}
\end{lemma}

In part~\ref{itm:factors} we prescribe the small prime factors of
the translates, leaving the number of large factors free. For
\(\kappa=tj\) this gives the simple identity
\begin{equation}\label{eq:factor}
                         U/t+j=j u_{tj}.
\end{equation}
The first divisor count in \eqref{eq:tails} bounds the contribution
of all ordinary terms, the second that of all changed terms.
We will also enlarge \(W\) to handle earlier changes. Its size
affects the threshold on \(X\) only. We defer the proof to
Section~\ref{sec:sieve}.

\section{The ordinary weights}\label{sec:ordinary}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
Choose \(L,k_0\) for the single normalized target \(x\) as in
Lemma~\ref{lem:match}. Fix \(k\ge k_0\) large enough for
Lemma~\ref{lem:sieve}, and set \(\delta=\gamma/2\). Suppose there
are first failures \(n\le m^{1+\delta}\) for arbitrarily large \(m\).
By Lemma~\ref{lem:bounded}, \(m/n\to0\). Take \(X\le n<2X\) dyadic
and choose \(U\) by Lemma~\ref{lem:sieve}.

At \(y=U/t<2n\), take \(1\le j\le H\) and use \eqref{eq:factor}.
For any selected divisor \(d\) of \(y+j\) its multiplier satisfies
\[
         a=\frac{y+j}{d}\le\frac{2n+H}{m}
           \ll X^{\delta/(1+\delta)}<X^\gamma
\]
for large \(X\). Thus \(a\) has no prime from \(u_{tj}\), so
\(a\mid j\) and \(a\mid y\). This gives \(F(y+j)=G_y(j)\) through
\(H\) places.

With \(M=0\) we now have \eqref{eq:match} and \eqref{eq:between}.
Since \(F(l)\le\tau(l)\), \eqref{eq:tails} gives \eqref{eq:late}.
Finally \eqref{eq:strict} gives \eqref{eq:abovestrict}. This
contradicts Lemma~\ref{lem:match}.
\end{proof}

\newpage
\section{Placing the changes before the target is known}\label{sec:placement}

\subsection{Which indices to change}

When \(n\) is much larger, the multiplier can contain a prime from
\(u_{tj}\). We must now deal with partial products. At scale \(X=2^i\)
take the positions and offsets of Section~\ref{sec:block} with \(U\)
from Lemma~\ref{lem:sieve}. Call this collection a block. Its \(k\) can
stay fixed or increase with \(i\). Take \(X\) sufficiently large for
the current \(k\), in particular \(X^\gamma>B\).

Return to the example \(y+3=3pp'\) of Section~\ref{sec:divisors}.
We want to keep the indices \(pp',3pp'\) ordinary and to change the
denominators at \(p,3p,p',3p'\). There is a small complication.
Another position in this block can use the same factorization,
since the same \(\kappa=tj\) can arise in several ways.
For example \(4\cdot3=6\cdot2\).
To illustrate the arithmetic without the size requirements in
\eqref{eq:U}, take \(U=2\,681\,078\,400\). Then
\[
 U/4+3=3pp',\qquad U/6+2=2pp',\qquad
                u_{12}=pp'=811\cdot275\,491 .
\]
The change at 811 removes an ordinary contribution at both places.
The second place also calls for changes at \(2p,2p'\). We cover
all such requests by allowing every divisor of \(\kappa\) as the
small factor. The accompanying check tests this example with the
moved digits included.

For each distinct \(\kappa\in\cK\), make two lists.
\begin{align}
  \text{Change}\quad &d=hv,\quad h\mid\kappa,\quad
          v\mid u_\kappa,\quad 1<v<u_\kappa .\label{eq:change}\\
  \text{Keep ordinary}\quad &d=h u_\kappa,\quad h\mid\kappa .
                                                    \label{eq:protect}
\end{align}
Every listed \(d\) exceeds \(X^\gamma\) and divides \(U+\kappa\).
It cannot occur for different offsets because it would divide their
nonzero difference, of size less than \(X^\gamma\). At one offset,
\((\kappa,u_\kappa)=1\) separates the two lists. For a changed \(d\)
the complementary divisor \((U+\kappa)/d\) also exceeds \(X^\gamma\).

Both lists together have size at most a constant \(C_k\) depending
only on \(k\). In fact \(u_\kappa\le2QX\), and each of its prime
factors exceeds \(X^\gamma\), so it has at most \(2/\gamma\) prime
factors with multiplicity for \(X\) large. This bounds its divisor
count by \(2^{2/\gamma}\). We take \(C_k\) nondecreasing and large
enough to bound the number of offsets in the block too.

\subsection{Where may the moved digits go?}\label{sec:alternatives}

Let \(E\) be the union of the change lists. We will arrange that no
index listed in one block is listed again. This keeps every index in
\eqref{eq:protect} ordinary forever. We also require the following
rule for \emph{each} block and \emph{every} \(d\in E\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{item:common}
Either \(d\) was changed at an earlier scale, \(d<X\), and \(d-1\)
divides every \(U/t\) in the block,
\item\label{item:none}
or \(d-1\) divides none of the \(U+\kappa'\), \(\kappa'\in\cK'\).
\end{enumerate}
Indeed, a moved digit at \(y+j\) requires \(d-1\mid y+j-1\),
hence \(d-1\mid U+t(j-1)\). In case~\ref{item:none} it is excluded
through \(H\) places. In case~\ref{item:common} it occurs at the
first place of every reading if \(d\) is selected. We can subtract
that common half. At any later place it requires \(d-1\mid j-1\).
Allowing the common half is what makes it possible to impose more
small-prime divisibilities as \(k\) increases.

\begin{lemma}\label{lem:placement}
For each sufficiently large \(k\) there is a threshold on \(X\)
depending only on \(k\) such that blocks can be chosen successively
with the disjointness and the rule above, whenever \(k\) is
nondecreasing and each scale exceeds its threshold.
\end{lemma}

\begin{proof}
Choose \(B=1+\max((4H)^4,\max\cK)\) at each \(k\).
We impose one more requirement when making a change at scale \(X\).
The integer \(d-1\) must have a prime factor greater than \(\log X\),
where \(\log\) denotes the natural logarithm. This will bound the
size of the old changes that can enter case~\ref{item:common}.

Fix the current \(k\) and its \(B\).
An earlier change made at scale \(Z\) for which all prime factors
of \(d-1\) are at most \(B\) must have \(Z\le\exp B\). Thus
\(d\le2Q\exp B\), since the earlier value of \(Q\) was no larger
than the present one. Enlarge \(W\) so that
\[
 t\ell\mid W\qquad\bigl(t\in\T,\ \ell\le2Q\exp B,\
                     p\mid\ell\ \Longrightarrow\ p\le B
                     \text{ for primes }p\bigr).
\]
This still uses only primes through \(B\), and \(W\) depends on
\(k\) alone. Take \(X>4Q\exp B\). Every such earlier change now
satisfies case~\ref{item:common} for every candidate \(U\).

By Lemma~\ref{lem:sieve} we have \(X^{1-o(1)}\) candidates.
All remaining exclusions will cost \(O_k(X^{1-\gamma/2})\) choices
in total for large \(X\). We can count them among \emph{all}
integers in the interval for \(U\), even before imposing the sieve.
There are \(O_k(\log X)\) earlier listed indices and offsets, since
each earlier block used parameter at most \(k\).

\smallskip
\noindent\emph{Old indices in the new block.}
A previously listed \(d\) can recur only if \(d>X^\gamma\)
and \(d\mid U+\kappa\). Per index and offset this excludes
\(O_k(X^{1-\gamma}+1)\) choices. For each earlier change outside
case~\ref{item:common} choose a prime \(p>B\) dividing \(d-1\).
If \(p\le X^\gamma\), the sieve already excludes \(p\mid U+\kappa'\)
for all \(\kappa'\in\cK'\), including zero. For a larger \(p\)
we exclude these divisibilities ourselves at the same cost per
index and offset. This gives case~\ref{item:none}.

\smallskip
\noindent\emph{New indices in old blocks.}
We must reject any candidate that would introduce a changed \(d\)
with \(d-1\) dividing some earlier \(U_{\rm old}+\kappa'_{\rm old}\).
There are only \(X^{o(1)}\) possible offending indices, since
these \(O_k(\log X)\) positive integers are \(O_k(X)\) and
\(\tau(l)=l^{o(1)}\). For the latter elementary bound, given
\(\xi>0\), use \(a+1\le p^{\xi a}\) for every \(a\ge1\)
once \(p^\xi\ge2\), absorbing a constant for each smaller prime.

The same count \(X^{o(1)}\) applies to \(d\) failing our extra
requirement. Indeed, for fixed \(0<\xi<1\) the number of integers
through \(2QX\) having every prime factor at most \(\log X\) is at most
\[
            (2QX)^\xi\prod_{p\le\log X}(1-p^{-\xi})^{-1}
            \le X^{\xi+o(1)} .
\]
The logarithm of the product is \(O_\xi((\log X)^{1-\xi})\),
by summing over all integers in place of primes. Let \(\xi\) tend
to zero. Each offending \(d\) that could enter \eqref{eq:change}
exceeds \(X^\gamma\) and divides some \(U+\kappa\), again costing
\(O_k(X^{1-\gamma}+1)\) candidates per offset.

\smallskip
\noindent\emph{New indices in their own block.}
The two conditions for interference are
\[
 U+\kappa=ad,\qquad d-1\mid U+\kappa',\qquad a,d>X^\gamma .
\]
For each \(d\le3\sqrt{QX}\) these congruences specify a single class
modulo \(d(d-1)\), since consecutive integers are coprime.
For each pair of offsets the count is therefore
\[
       \ll_k\sum_{X^\gamma<d\le3\sqrt{QX}}
                  \left(\frac{X}{d(d-1)}+1\right)
             \ll_k X^{1-\gamma}+\sqrt X .
\]
For larger \(d\), reducing \(ad-\kappa+\kappa'\) modulo \(d-1\)
gives \(d-1\mid a+\kappa'-\kappa\). But \(a>X^\gamma\) and
\(a\le2QX/d<2d/9\). The offsets are bounded in terms of \(k\),
so the proposed multiple is strictly between zero and \(d-1\).

This proves the asserted exclusion bound. A candidate remains,
uniformly in all earlier choices subject to our requirements.
The induction starts with empty earlier lists.
\end{proof}

\subsection{Counting all changes through a given exponent}

The scale at which we specify a change can be much larger than its
index. To count correctly we use the lower bound \(d>X^\gamma\)
at the \emph{last} scale that contributes.

Replace \(g\), if necessary, by a nondecreasing minorant tending to
infinity and bounded above by \(\log(2X)\) for large \(X\). We can
use the minimum of this logarithm and \(\inf_{u\ge X}g(u)\). At
\(X=2^i\) let \(k=k(i)\) tend to infinity so slowly that it never
decreases, all preceding thresholds hold, and
\begin{equation}\label{eq:slow}
             X^\gamma\ge k,\qquad C_k/\gamma\le g(X^\gamma).
\end{equation}
Here \(\gamma=\gamma(k)\). For each fixed \(k\) all requirements
hold above a fixed threshold, so we may pass to the next integer
\(k\) as late as necessary. We may also start with \(k\) larger
than any initial segment to be left unchanged.

If any change has index at most \(Z\), let \(i\) be the last scale
index producing such a change. This exists by \eqref{eq:slow}.
For its \(k\) we have \(2^{i\gamma}<Z\). Thus
\begin{equation}\label{eq:count}
          \#(E\cap[1,Z])\le i C_k
              \le (C_k/\gamma)\log_2 Z\le g(Z)\log_2 Z .
\end{equation}
For fixed \(k\) the first two inequalities give \(O_k(\log Z)\)
directly. In both cases \(E\) has density zero.

\subsection{The same sequence works at every later halving}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Take the increasing-parameter construction and fix any normalized
rational target \(x\). For a prescribed finite list we instead fix
\(k\) large enough for Lemmas~\ref{lem:match}, \ref{lem:sieve}
and~\ref{lem:placement} for the entire list, starting sufficiently late
to leave the requested initial segment unchanged.

Suppose there are first failures for arbitrarily large \(m\).
By Lemma~\ref{lem:bounded}, \(m/n\to0\). Take the block with
\(X\le n<2X\). Eventually \(k\ge k_0\) from Lemma~\ref{lem:match}.
Let \(M\) be the number of \emph{selected} changes satisfying
case~\ref{item:common} of Section~\ref{sec:alternatives} for this
block. At every position \(y=U/t\) subtract their \(M\) copies at
the first place. This leaves nonnegative coefficients \(A_y(j)\).
Since all those changes have \(d<X\le n\), we have left every
copy of \(v_n\) intact. Thus \eqref{eq:strict} gives
\eqref{eq:abovestrict} in the tested range for large \(n\).

In \eqref{eq:factor}, for \(j\le H\), an ordinary divisor can only
be \(h\) or \(h u_{tj}\) with \(h\mid j\). Indeed, every partial
product was changed by \eqref{eq:change}. Every index of the
second kind was kept ordinary by \eqref{eq:protect}. At \(j\le L\)
the first kind cannot be selected once \(m>L\), and the second kind
gives exactly \eqref{eq:G}, by taking \(a=j/h\).
At \(2\le j\le L\) no moved digit can contribute, because that
would require \(d-1\mid j-1\) with \(d-1\ge m\). This proves
\eqref{eq:match}, including \(j=1\) after the subtraction.

For \(L<j\le H\) both kinds of ordinary divisors together give at
most \(2\tau(j)\) contributions, and changed terms at most
\(\tau(j-1)\). This proves \eqref{eq:between} even if \(H>m\).
For \(j>H\), \eqref{eq:F} and \eqref{eq:tails} give \eqref{eq:late}.
Lemma~\ref{lem:match} now rules out these failures.

Thus for every sufficiently large \(m\) the remainder tends to zero.
The representation is infinite by the denominator argument in
Section~\ref{sec:first}, and unique by \eqref{eq:gap}.
\end{proof}

\section{Finding the positions by a sieve}\label{sec:sieve}

It remains to prove Lemma~\ref{lem:sieve}. There are two demands.
For the first \(H\) places we want no small primes beyond the
prescribed factors. For later places a large divisor count could
still spoil the reading, but its cost is discounted by \(2^{-j}\).
A polynomial bound in \(H\) and \(j\) for the \emph{average} divisor
count is therefore enough. A bound with an unspecified constant
depending on \(W\) would be useless, since \(W\) is chosen after \(H\).

We use the idea of weakening the sieve as the shift grows, as in
Tao and Ter\"av\"ainen \cite[Section~1.2]{TT}. Here elementary
inclusion--exclusion in separate ranges of primes gives the estimates
we need for all the \(U/t\) at once.

\subsection{What to exclude at each prime}

Write \(U=Wz\) with \(z\) in the interval given by \eqref{eq:U},
of length \(N=QX/(kW)\). The conditions on \(W\) give
\(\operatorname{ord}_p(U+\kappa)=\operatorname{ord}_p(\kappa)\) for \(p\le B\). For larger primes put
\[
 K=2H^2,\qquad z_i=X^{\gamma/i^3}\quad(i\ge1).
\]
In the range \(z_{i+1}<p\le z_i\), \(p>B\), forbid
\begin{equation}\label{eq:sieveres}
 U\equiv0\quad\text{or}\quad U\equiv-tj\pmod p,\qquad
 t\in\T,\quad 1\le j\le\min(Hi,\lfloor p/(4H)\rfloor).
\end{equation}
As \(p\nmid W\), these exclude the same number \(\nu_p\) of distinct
classes of \(z\), with \(\nu_p\le\min(Ki,p/2)\). Every \(j\le H\)
is included at every such prime, giving part~\ref{itm:factors} of
the lemma. Later shifts are sieved only up to a smaller power of \(X\).
We explain below why \(z_i\) uses the third power of \(i\).

\subsection{Counting survivors and their residue classes}

First model the residues of \(z\) at the different primes as
independent and uniform. Write
\[
       V_i=\prod_{\substack{z_{i+1}<p\le z_i\\p>B}}
                   (1-\nu_p/p),\qquad V=\prod_i V_i .
\]
Counting the prime factors in \(\lfloor u\rfloor!\) gives
\(\sum_{p\le u}(\log p)/p\le2\log u\), since
\(\lfloor u/p\rfloor\ge u/(2p)\) for \(p\le u\).
The sum of \(1/p\) in range \(i\) is therefore at most
\(2\log z_i/\log z_{i+1}\le16\). The expected number of hits on
forbidden classes in the range is at most \(16Ki\), and
\(V_i\ge\exp(-32Ki)\). Only \(O((\log X)^{1/3})\) ranges are
nonempty. Thus \(V=X^{-o(1)}\) for fixed \(k\).

Since we expect at most \(16Ki\) hits, we retain terms involving
\(O(Ki)\) primes in this range. Each prime is at most
\(z_i=X^{\gamma/i^3}\), so their product costs only
\(O(K\gamma/i^2)\) in the exponent of \(X\), summable over \(i\).

Let \(R_i\) count the primes hit in range \(i\). Truncate
\(\sum_{a\ge0}(-1)^a\binom{R_i}{a}\) at the even order
\(L_i=1000Ki\) and at \(L_i-1\). The two sums bound the indicator
of \(R_i=0\) from above and below, by the alternating binomial
identity. Write \(P_i\) for the upper sum and
\(\Delta_i=\binom{R_i}{L_i}\) for the difference. In the model,
\[
            {\bf E}\Delta_i
            \le \frac{(16Ki)^{L_i}}{L_i!}
            \le 2^{-i-5}V_i ,
\]
by \(L_i!\ge(L_i/e)^{L_i}\) and the lower bound for \(V_i\).
For all ranges together we use the bounds
\[
 \prod_i P_i-\sum_i\Delta_i\prod_{h\ne i}P_h
       \ \le\ \ind_{\{\text{no hits}\}}\ \le\ \prod_i P_i .
\]
Indeed each upper sum is nonnegative, so replacing the true
indicators by upper sums one at a time costs at most the displayed
sum of differences. By independence across ranges the upper
expectation is at most \(V\prod_i(1+2^{-i-5})<2V\), and the
lower expectation is at least \(V-2V\sum_i2^{-i-5}>V/2\).

To transfer these estimates to the interval, expand each product.
Each term specifies one residue at each of a set of distinct primes.
By the Chinese remainder theorem the interval count differs from
\(N\) times its model probability by at most one. The number of
terms, counting repetitions and using only nonempty ranges, is at most
\begin{align*}
 \bigl(1+O((\log X)^{1/3})\bigr)\prod_i(1+Ki z_i)^{L_i}
 &\le X^{1000K\gamma\sum_{i\ge1}i^{-2}+o(1)}
 \le X^{1/16}.
\end{align*}
In fact the contribution of the factors \(1+Ki\) to the logarithm
is \(O_k((\log X)^{2/3}\log\log X)\). Thus the error is negligible
compared to \(NV=X^{1-o(1)}\), and the number of survivors is
between \(NV/3\) and \(3NV\) for large \(X\).

We need one further consequence. Choose \(z\) uniformly among
these survivors. For any modulus \(d\ge1\) and residue \(b\),
\begin{equation}\label{eq:res}
          \Pr(z\equiv b\bmod d)
             \ll \frac{2^{\omega(d)}}d+X^{-3/4},
\end{equation}
where \(\omega(d)\) counts the distinct prime factors.
To bound the numerator, drop the sieving conditions for \(p\mid d\).
This increases \(V\) by a factor at most \(2^{\omega(d)}\).
The remaining specifications combine with \(z\equiv b\bmod d\)
by the same Chinese remainder theorem. The model main term gains
a factor \(1/d\), and the absolute error is still at most \(X^{1/16}\).
Dividing by the lower bound for the survivor count proves
\eqref{eq:res} with an absolute implied constant once \(X\) is large
in terms of the fixed data.

\subsection{The two tails}

Fix \(t\in\T\), \(y=U/t\) and \(H\le l\le\sqrt X\). To estimate
\(\tau(y+l)\), remove \(g_0=(l,W/t)\le l\). The integer
\[
                   R=\frac{y+l}{g_0}
                     =\frac{W}{t g_0}z+\frac{l}{g_0}
\]
is a linear form with coprime coefficients. Thus \(d\mid R\)
either is impossible or imposes a single class on \(z\bmod d\).

Put \(s=\lceil l/H\rceil\). Every prime divisor of \(R\) is
at most \(4Hl\) or greater than \(z_s\). Indeed, a prime through
\(B\) would have to divide \(l\), since it divides \(W/t\).
If \(p>B\) and \(4Hl<p\le z_s\), then \(p\) is in a range
\(i\ge s\) and \eqref{eq:sieveres} forbids \(p\mid U+tl\).
This is where the sieve for later places enters.

The sum of reciprocals of the allowed primes through \(6X\) is
\(O(1+\log(Hl))\) with an absolute constant. To see this directly,
split a range \(A<p\le D\), \(2\le A<D\), at \(A,A^2,A^4,\ldots\).
The factorial bound above gives at most 4 per piece, so the sum is
\(O(1+\log(\log D/\log A))\). Apply this up to \(4Hl\) and from
\(\max(2,z_s)\) to \(6X\), adding the prime 2 if needed.
For the second range the ratio of logarithms is at most
\(2s^3/\gamma\), a polynomial in \(H,l\).

Since \(R\le6X\), pair divisors of \(R\) with their complements and
use \eqref{eq:res} up to \(\sqrt{6X}\). Denoting the allowed primes
through \(6X\) by \(\mathcal P\), we get
\[
 {\bf E}\,\tau(R)\ll
       \prod_{p\in\mathcal P}\left(1+\frac2{p-1}\right)+X^{-1/4}.
\]
The product sums the main terms \(2^{\omega(d)}/d\) over integers
supported on \(\mathcal P\). The reciprocal sum bound and
\(\tau(g_0)\le l\) now give
\[
                  {\bf E}\,\tau(y+l)\ll(Hl)^C
\]
with an absolute constant and exponent \(C\).

Use this for \(l=j\) and \(l=j-1\) when \(H<j\le\sqrt X\).
For larger \(j\), the trivial bound \(5X+j\) suffices. The expected
left side of \eqref{eq:tails} is consequently
\[
       \ll H\sum_{j>H}2^{-j}(Hj)^C
          +H\sum_{j>\sqrt X}2^{-j}(5X+j).
\]
The first term is \(o(1/k)\) as \(k\to\infty\) because \(H=k^2\).
For each sufficiently large \(k\) we can then take \(X\) so large
that the expectation is below \(1/(4k)\). At least three quarters
of the survivors satisfy \eqref{eq:tails}, completing the proof
of Lemma~\ref{lem:sieve}.

\section{How the selections differ}\label{sec:end}

How much must the selection change at each halving? What happens
if we keep the selection and restore the original denominators?
We can answer both questions by comparing two sums.

At index \(d\) we may omit the term, take \(w_d\), or, for \(d\ge3\),
take \(1/(2^d-2)=w_{d-1}/2\). Compare two sums \(S,S'\) made this way.
Let \(J\) consist of the indices where the choices differ, counting
a change of denominator at a selected index as a difference.

\begin{lemma}\label{lem:diff}
If \(\sum_{d\in J}1/d<\infty\), then \(S-S'\) is rational if and only
if \(J\) is finite.
\end{lemma}

\begin{proof}
Doubling gives two copies of \(w_d\) for an ordinary term and
one copy of \(w_{d-1}\) for a changed term. Parity will therefore
detect each disagreement about a changed term.

Let \(a_d\) be the indicator of taking the ordinary term in \(S\)
minus the corresponding indicator in \(S'\), and define \(b_d\)
likewise for the changed term. Then
\[
 2(S-S')=\sum_{r\ge1}\frac{2a_r+b_{r+1}}{2^r-1},\qquad
 \sum_{r\ge1}\frac{|2a_r+b_{r+1}|}{r}
 \le 4\sum_{d\in J}\frac1d ,
\]
since \(1/(d-1)\le2/d\) for \(d\ge3\). By our earlier theorem on
sparse Lambert sums \cite[Theorem~1]{Sparse}, rationality is equivalent
to \(2a_r+b_{r+1}=0\) for all sufficiently large \(r\).
As \(b_{r+1}\in\{-1,0,1\}\), this forces both \(b_{r+1}=0\) and
\(a_r=0\). Thus the two choices agree eventually. The converse is
immediate.
\end{proof}

\begin{corollary}\label{cor:halves}
Fix a positive rational \(x\) and write \(D_m=D(x,m)\) in
Theorem~\ref{thm:fixed}. For any two distinct sufficiently large
\(m,m'\),
\[
                         \sum_{d\in D_m\mathbin{\triangle}D_{m'}}\frac1d
                         =\infty .
\]
\end{corollary}

\begin{proof}
Here \(J=D_m\mathbin{\triangle}D_{m'}\). If its reciprocal sum
converged, \(J\) would be finite by Lemma~\ref{lem:diff}, since both
sums are rational. A finite signed sum of the \(v_d\) has reduced
denominator odd or twice odd. Yet for \(m'>m\) the difference
\(x(2^{m'-m}-1)/2^{m'}\) has reduced denominator divisible by four
for all large \(m'\), since \(2^{m'-m}-1\) is odd.
\end{proof}

\subsection{Restoring the original denominators}

The cap \(g(X)\le\log(2X)\) imposed before \eqref{eq:slow}
matters here. By \eqref{eq:count}, our \(E\) has only \(O((i+1)^2)\)
indices in \([2^i,2^{i+1})\), however fast the original \(g\) grows.
Thus \(\sum_{d\in E}1/d\ll\sum_{i\ge0}(i+1)^2\,2^{-i}<\infty\).

\begin{corollary}\label{cor:restore}
For this \(E\) and any representation \eqref{eq:goal},
\[
            \sum_{d\in D}\frac1{2^d-1}\in\Q
            \quad\Longleftrightarrow\quad
            D\cap E\ \text{is finite}.
\]
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:diff} to \(x/2^m\) and the restored sum.
They disagree exactly on \(A=D\cap E\). Explicitly,
\[
  2\biggl(\frac{x}{2^m}-\sum_{d\in D}w_d\biggr)
   =2\sum_{d\in A}\frac{1}{(2^d-2)(2^d-1)}
   =\sum_{r\ge1}\frac{\ind_A(r+1)-2\ind_A(r)}{2^r-1}.
\]
The odd coefficients record precisely the indices \(r+1\in A\).
\end{proof}

Could we restore the denominators and also adjust the selection,
say at the square indices? More generally, suppose the new selection
\(D'\) satisfies \(\sum_{d\in D\mathbin{\triangle}D'}1/d<\infty\).
Comparing \(x/2^m\) with the ordinary sum on \(D'\) gives
\[
             J=(D\mathbin{\triangle}D')\cup(D\cap E).
\]
By Lemma~\ref{lem:diff} the ordinary sum is rational precisely when
both sets in this union are finite. In particular, changing the
selection at infinitely many squares and nowhere else always gives
an irrational ordinary sum.

A single representation in Theorem~\ref{thm:fixed} using only finitely
many changed terms would give an infinite rational subsum of the
original series. Whether any of our representations does so remains
open, as does Erd\H{o}s problem~257.

\section*{Verification}

Extract \texttt{fixed-mersenne-shifts-checks.zip} and run
\texttt{python3 checks/check.py}. The checks cover all 4,096 binary
words of length 12, 10,922 first failures, the block in
Section~\ref{sec:placement} and the coefficient identity in
Lemma~\ref{lem:diff} for all 104,976 pairs of selections through
index 6. The proofs are independent of these checks.

An independent AI audit of the 15-page draft of 15 December 2026
checked the proofs of both theorems and Lemmas~3--7, the exposition
and the examples. We added Lemma~\ref{lem:diff} and
Corollaries~\ref{cor:halves} and~\ref{cor:restore} afterwards,
following observations in that audit.

\end{document}